\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref,booktabs}
\hypersetup{hidelinks,pdftitle={On-shell tensor-wave identification of a curvature-gradient gravitational law},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\dd}{\mathrm d}
\newcommand{\J}{\mathcal J}

\title{On-shell tensor-wave identification of a curvature-gradient gravitational law: sharp continuum stability and finite time data}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\quad \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We identify a curvature-gradient action $R+F(R,\nabla R\cdot\nabla R)$ from calibrated mixed Einstein--matter FLRW histories and actual unforced tensor waves. Exact homogeneous and wave agreement with Einstein gravity forces $F=0$ on the attained chamber. For continuous raw records we prove upper rates $\delta^{(r-1)/r}$ for the kinetic coefficient and its derivative and $\delta^{r/(r+2)}$ for the action on arbitrary fixed $C^r$ caps, sharp on a sufficiently large fixed cap. Small action amplitude improves the first two rates. The proof combines relative weak-wave identities, physical transverse observability and a two-scale degenerate-profile argument with genuine same-background exact lower families. A single common positive time per available start also yields a quantitative Einstein-null inverse. These claims are restricted to this physical model.
\end{abstract}
\section{Model and observations}
Use signature $(-+++)$, fixed gravitational coupling $\kappa>0$, and
\[
 S_g=(2\kappa)^{-1}\int\sqrt{|g|}\,[R+F(R,Z)],\qquad Z=g^{ab}\partial_a R\partial_b R .
\]
The matter action consists of two independent homogeneous shift-symmetric kinetic scalars of Lagrangians $X_1^3+X_2^4$, where $X_i=-g^{ab}\partial_a\phi_i\partial_b\phi_i/2$. No matter recalibration is allowed. For $X>0$ the pressure and density of $X^p$ are $X^p$ and $(2p-1)X^p$, so their equations of state are $1/5$ and $1/7$. We take the expanding flat Einstein FLRW branches with both densities positive; the scalar currents and Einstein equations give $\dot\rho_i=-3H(1+w_i)\rho_i$.
Writing $x=\kappa\rho_1$, $y=\kappa\rho_2$, $S=x+y$,
\begin{align}
 H&=\sqrt{S/3},\quad R=r_0x+s_0y,\quad r_0=2/5,\ s_0=4/7,\nonumber\\
 D&=a_0 x\partial_x+b_0y\partial_y,\quad a_0=18/5,\ b_0=24/7,\quad V=-HD,\nonumber\\
 A_0&=(12/25)x+(32/49)y,\quad VR=-3HA_0,\quad Z=-3SA_0^2,\quad
 \dot H=R/6-2S/3 .\label{state}
\end{align}
Every positive pair is a legitimate local Einstein--scalar initial density state, with scalar velocities chosen to realize it and scale factor normalized at the start. Introduce $W=s_0\partial_x-r_0\partial_y$; then $WR=0$, $WS=s_0-r_0=6/35$, $WA_0=16/1225$, so $WZ=-3[(WS)A_0^2+2SA_0 WA_0]<0$. The coordinate map $(x,y)\mapsto(R,Z)$ is locally invertible and globally one-to-one: on each fixed-$R$ positive segment, $Z$ is strictly monotone. It is an analytic diffeomorphism of the positive quadrant onto its open image.

Fix a nondegenerate compact rectangle $\J$ inside that image. The homogeneous observation contract requires that all local Einstein histories in the rectangle with the same matter fields also solve the candidate full equations exactly. The additional observation is a genuine linear transverse-traceless (TT) tensor waveform with fixed nonzero comoving wavenumber $k$, calibrated amplitude and nontrivial initial data, on each matching history segment. This is an on-shell unforced wave, not a probe by prescribed off-shell metric jets. We assume $F$ smooth on a neighborhood and a positive tensor kinetic factor $1+U$, where $U$ is defined in \eqref{Euler} below.

\begin{theorem}[Exact tensor rigidity]
If the candidate and Einstein homogeneous records agree as specified and one nontrivial TT waveform agrees on every local matching segment, then $F=0$ on $\J$. Conversely, smooth $F$ vanishing on $\J$ gives the same homogeneous and linear TT equations there.
\end{theorem}

For stability fix nested compact nondegenerate invariant rectangles
$\J\subset\operatorname{int}\J_m\subset\operatorname{int}\J_+$
and exact homogeneous matching throughout $\J_+$, with
$\|F\|_{C^r(\J_+)}\le M$ ($r\ge5$ integer) and $1+U\ge\mu>0$.
At all starts in $\J_m$ the calibrated unforced wave has
$a(0)=1$, $h(0)=0$, $h'(0)=1$ and fixed $k\ne0$, over a common
fixed $T_0>0$ within $\J_+$. The following results concern raw waveform amplitude, not measured derivatives. Define $g=VU$.

\begin{theorem}[Continuous raw-wave stability]\label{thm:cont}
For the above class and a pair $F_1,F_2$, let
$d=\sup_{[0,T_0]\times\J_m}|h_1-h_2|$. If $F_2=0$ (GR null), or
more generally if $\|F_2\|_{C^0(\J_+)}\le\varepsilon_0$ for a
sufficiently small fixed $\varepsilon_0>0$ depending only on the
physical geometry, then
\[
 \|U_1-U_2\|_{\J}\le Cd,\quad
 \|g_1-g_2\|_{\J}\le Cd^{(r+1)/(r+2)},\quad
 \|F_1-F_2\|_{\J}\le Cd^{r/(r+2)} .
\]
The constants depend only on the fixed prior and geometry.
On a fixed small attained chamber of the model, with positive
prior slack, $0<\mu<1$, and both laws satisfying the small-amplitude
cap, the deterministic minimax $C^0(\J)$ errors from continuous
raw records with absolute tolerance $\delta$ have the sharp
respective orders $\delta$, $\delta^{(r+1)/(r+2)}$,
$\delta^{r/(r+2)}$ for targets $U,g,F$.
\end{theorem}
The smallness condition is on the action amplitude, not the entire
$C^r$ norm. The upper relative to GR does not need this extra cap
on the candidate. The lower will use the stated fixed small
chamber; no arbitrary large-domain sharpness is implied.

\begin{theorem}[Unrestricted-amplitude continuum stability]\label{thm:large}
For the same homogeneous and raw data contract, without a small action-amplitude limit, any two legal laws satisfy
\[
 \|U_1-U_2\|_\J+\|g_1-g_2\|_\J\le C d^{(r-1)/r},\qquad
 \|F_1-F_2\|_\J\le C d^{r/(r+2)}.
\]
For one fixed sufficiently large finite cap and fixed small common attained geometry with positive slack, the deterministic targetwise minimax orders are exactly $\delta^{(r-1)/r}$ for $U,g$ and $\delta^{r/(r+2)}$ for $F$. Exact coincident records imply equality of the two action corrections. The matching lower is existential for a sufficiently large cap, not for every prescribed cap; Theorem \ref{thm:cont} gives the improved small-amplitude regime.
\end{theorem}

\begin{theorem}[Prescribed finite time data at all starts]\label{thm:finite}
Under the same exact homogeneous and regularity contract, relative to GR,
if at every start in $\J_m$ the raw error at a single common positive
time $\eta$ is at most $\delta$, then for fixed sufficiently small
$\eta>0$,
\[
 \|U\|_{\J}\le C(\delta\eta^{-2}+\eta^{r+1}),\qquad
 \|F\|_{\J}\le C(\delta\eta^{-3}+\eta^{r}).
\]
Choosing $\eta=c_0\delta^{1/(r+3)}$ gives
$O(\delta^{(r+1)/(r+3)})$ and $O(\delta^{r/(r+3)})$, respectively.
The all-start assumption is essential. Alternatively a uniform dense
time grid of mesh $O(\delta^{1/(r+3)})$ at all starts yields the
continuous uppers of Theorems \ref{thm:cont} and \ref{thm:large}, with their respective pairwise scope.
No optimal finite-tag or finite-start count is claimed.
\end{theorem}
\section{True tensor equation}
Under a compact inverse-metric variation, $\delta Z=R_aR_b\delta g^{ab}+2R^a\partial_a\delta R$. Integration by parts combines the coefficient of $\delta R$ into $U=F_R-2\nabla_a(F_Z\nabla^a R)$. The standard Ricci-scalar variation, integrated against $U$, gives the correction Euler tensor
\begin{equation}
 E_{ab}=-g_{ab}F/2+F_Z R_aR_b+U R_{ab}+(g_{ab}\Box-\nabla_a\nabla_b)U .
 \label{Euler}
\end{equation}
Indeed the derivative boundary terms in $\delta R$ give $(g_{ab}\Box-\nabla_a\nabla_b)U$ with the stated inverse-metric sign. Matching full homogeneous equations means $E_{00}=e=0$ and $E^i{}_j=P_e\delta^i_j=0$.

In synchronous TT coordinates, $g_{00}=-1,g_{0i}=0,g_{ij}=a^2(\delta_{ij}+h_{ij})$, with $\partial_i h_{ij}=0$ and $h^i_i=0$ to first order. For $K^i_j=g^{il}\dot g_{lj}/2$, $\delta K^i_j=\dot h^i_j/2$, $\delta\operatorname{tr}K=0$. The flat spatial metric variation gives $\delta({}^{(3)}R^i_j)=-\Delta h^i_j/(2a^2)$.
Using $R^i_j={}^{(3)}R^i_j+\dot K^i_j+(\operatorname{tr}K)K^i_j$ gives
\[
 \delta R^i_j=\tfrac12(\ddot h^i_j+3H\dot h^i_j-a^{-2}\Delta h^i_j).
\]
The trace, time-time and mixed time-space Ricci variations vanish: $R_{00}=-\partial_t\operatorname{tr}K-\operatorname{tr}(K^2)$, $R_{0i}$ is the divergence-minus-trace-gradient constraint, and the TT perturbations have zero trace and divergence. Thus $\delta R=0$, $\delta Z=0$ (also $\delta g^{a0}=0$), and $\delta F_R=\delta F_Z=0$. Since $\delta\sqrt{|g|}=0$, the divergence representation of $\nabla_a(F_Z\nabla^a R)$ shows $\delta U=0$ and similarly $\delta\Box U=0$.

For homogeneous $U$, the mixed spatial Hessian $\nabla^i\nabla_j U=-K^i_j\dot U$. The mixed $-F\delta^i_j/2$ term has zero variation and the $F_ZR^i R_j$ term has no TT contribution. Therefore the mixed gravitational equation varies as
\[
 2\delta(G^i{}_j+E^i{}_j)
 =(1+U)(\ddot h^i_j+3H\dot h^i_j-a^{-2}\Delta h^i_j)+\dot U\dot h^i_j .
\]
No tensor matter source is hidden here: for the homogeneous kinetic scalars $T^i_j=P\delta^i_j$ and $\delta\phi_i=0$ gives $\delta X_i=0$, hence the mixed TT stress variations vanish. Their current equations have zero variation because the volume and inverse time column have zero first variation. The time-time and time-space correction constraints vanish for the same reasons, including $\delta\Gamma^0_{00}=\delta\Gamma^0_{0i}=0$.
Consequently each actual linearized polarization at fixed $k\ne0$ obeys
\begin{equation}
 h''+(3H+f)h'+k^2a^{-2}h=0,\qquad f=\frac{VU}{1+U}.\label{TT}
\end{equation}
The Einstein reference omits $f$, with identical calibration. In the exact waveform problem subtraction gives $(VU)h'=0$. A nontrivial Einstein waveform cannot have $h'=0$ on an open interval: the ODE would imply $h=0$ there because $k\ne0$, and uniqueness would imply the trivial waveform. By continuity $VU=0$ throughout the matching segments, and then $V^2U=0$. This alone does not force $U=0$: the remaining homogeneous constraints are essential.

\section{Compatible transport and exact rigidity}
Put $p^2=-Z>0$, $g_1=VU$, $Vg_1=V^2U$. On the homogeneous background $\Box U=-Vg_1-3Hg_1$. Formula \eqref{Euler} gives
\begin{align*}
 e&=F/2+p^2F_Z-3(\dot H+H^2)U+3Hg_1,\\
 P_e&=-F/2+(\dot H+3H^2)U-Vg_1-2Hg_1.
\end{align*}
Setting both to zero and using \eqref{state} yields the exact relations
\begin{equation}
 F=A U+Q,\quad p^2F_Z=B U+N,\quad
 \begin{cases}
 A=(R+2S)/3,&Q=-2Vg_1-4Hg_1,\\
 B=(R-4S)/3,&N=Vg_1-Hg_1.
 \end{cases}\label{bg}
\end{equation}
Here $A>0$. Apply $W$ to $F$ at fixed $R$, so $WF=F_ZWZ$. We obtain
\begin{equation}
 WU-q_0 U=\frac{WZ}{A p^2}N-\frac{WQ}{A},\qquad
 q_0=\frac{(R-4S)WZ/p^2-2(s_0-r_0)}{R+2S}.\label{W}
\end{equation}
Also $DU=-g_1/H$. Define the real one-form $\alpha=L_x\dd x+L_y\dd y$ by $\alpha(D)=0$, $\alpha(W)=q_0$. Its coefficients are
\[
 L_x=\frac{q_0 b_0y}{s_0b_0y+r_0a_0x},\qquad
 L_y=-\frac{q_0 a_0x}{s_0b_0y+r_0a_0x}.
\]
All denominators are strictly positive. The analytic connection has nontrivial exterior derivative. In fact algebra gives
\[
 \begin{split}
 L_x&=60y\,\mathcal P/\mathcal D,\qquad L_y=-63x\,\mathcal P/\mathcal D,\\
 \mathcal P&=2352x^2+5005xy+2600y^2,\\
 \mathcal D&=(x+y)(14x+15y)(147x+200y)^2.
 \end{split}
\]
At $(1,1)$, direct rational differentiation gives
\[
 (\partial_yL_x-\partial_xL_y)(1,1)=\frac{87214947}{140554388972}\ne0.
\]
Clearing positive denominators shows that the curvature cannot vanish on any open subset of the positive quadrant. This statement concerns the fixed physical coefficients, not analyticity of the unknown $F$.

If $g_1=Vg_1=0$, then $DU=0$ and $WU=q_0U$, equivalent to $\partial_xU=L_xU$, $\partial_yU=L_yU$. Commuting derivatives gives $(\partial_yL_x-\partial_xL_y)U=0$. If $U$ were nonzero anywhere in the open preimage of the invariant rectangle, continuity would yield a nonempty open set where the analytic curvature vanishes, impossible. Thus $U=0$, so $F=0$ by \eqref{bg}. Continuity extends the result to the compact boundary. Conversely smooth $F=0$ on the rectangle has all derivatives zero in its interior and by continuity at the boundary, so both homogeneous and TT corrections vanish. This proves Theorem 1.

\section{Averaged holonomy and raw-wave stability}
We first give the weak identity for an actual pair. Write $K_i=1+U_i$,
$u=K_1-K_2$, $\theta=u/K_2$, $w=h_1-h_2$, $b=3H$, $c=k^2/a^2$.
The divergence-form TT equation is $(K_i h_i')'+bK_i h_i'+cK_i h_i=0$.
Subtracting exactly using the world-2 equation gives
\begin{equation}
 (K_1w')'+bK_1w'+cK_1w=-K_2h_2'\theta'.\label{relative}
\end{equation}
Indeed $-(u h_2')'-buh_2'-cuh_2=-h_2'(u'-uK_2'/K_2)$.
The factors $K_i\ge\mu$ have uniformly controlled time derivatives through order $r-2$, and the ODE gives uniform bounds on $h_i$ through derivative $r-1$. As $h_i'(0)=1$, there is a fixed $0<\tau\le T_0$ such that $h_i'\ge1/2$ on $[0,\tau]$ on every calibrated trajectory. Take any nonnegative normalized smooth $\rho$ compactly supported in $(0,\tau)$; set $\varphi(t)=\int_t^\tau\rho(s)\dd s$, $\psi=\varphi/(K_2 h_2')$. Multiplying \eqref{relative} and integrating twice gives
\begin{equation}
 -\theta(z)+\int_0^\tau\rho(t)\theta(\Phi_t z)\dd t
 =\int_0^\tau[-(K_1\psi')'+(bK_1\psi)'-cK_1\psi]w\dd t .
 \label{weak}
\end{equation}
All initial boundary terms vanish by calibrated $w=w'=0$ at zero; $\psi,\psi'$ vanish near $\tau$. The multiplier has uniformly bounded $L^1$ norm for a fixed bounded smooth weight family, requiring only two derivatives of $K_2$ and three of $h_2$. Thus the right side is $O(d)$ in the true raw-data norm. The unknown multiplier is used for a conditional stability proof, not as data.

Choose a small local flow-time chart $(s,\xi)$, $V=\partial_s$, inside the full starting-state chamber. On a short closed central longitudinal interval $[s_0-a,s_0+a]$ with $a<\tau/8$, choose one fixed normalized smooth weight supported in the later strip $(s_0+\tau/2,s_0+3\tau/4)$ within the extended actual flow chart and $\J_+$. This is possible by first shrinking the chart and $\tau$ using compact interior margins. At start $s$, the shifted weight $\rho_s(t)=\rho_f(s+t)$ meets the assumptions of \eqref{weak} and has uniform derivatives. Its average is the same physical future average for every $s$ on the slice at fixed $\xi$. This remains true even though the reset scale factor and each wave at different starts need not coincide: the state function $\theta$ follows $V$ and each individual equation uses its own calibrated $a(0)=1$.
Consequently neighboring starts have longitudinal oscillation of $\theta$ at most $Cd$.

Now use coordinates $(R,\xi)$ in a fixed small closed box, $V=v\partial_R$, $W=w_*\partial_\xi$, $v,w_*\ne0$. Shrink it into a chart with the common-future property. For fixed $R_*$ in this box let $\theta_*(\xi)=\theta(R_*,\xi)$; then
\[
 u=\theta_* K_2+E,\qquad \|E\|_\infty\le Cd .
\]
Write $c_*=q_0/w_*$, $m=WZ/(w_* A p^2)$, and $Q_i,N_i$ as in \eqref{bg}. The exact equation \eqref{W}, divided by $w_*$, is
\begin{equation}
 \partial_\xi(U_i+Q_i/A)=c_*U_i+mN_i+Q_i(1/A)_\xi .
 \label{averaged}
\end{equation}
For any normalized nonnegative compact smooth longitudinal weight $\phi(R)$, define
\[
 Z_i=\int\phi(U_i+Q_i/A)\dd R=\int\phi F_i/A\dd R,\quad
 D_*=1+Z_2,\quad \Delta Z=Z_1-Z_2,\quad a_\phi=\int\phi c_*\dd R .
\]
Since $V\theta_*=0$, $\Delta g=\theta_*g_2+VE$, and $V\Delta g=\theta_*Vg_2+V^2E$. For every smooth fixed coefficient $\beta$,
\[
 \int\phi\beta VE=-\int(\phi\beta v)_R E,\qquad
 \int\phi\beta V^2 E=\int[v(\phi\beta v)_R]_R E .
\]
Both are $O(d)$ with no boundary terms by compact support. Substituting the exact $Q,N$ of \eqref{bg} into \eqref{averaged} gives
\begin{equation}
 \Delta Z=\theta_*D_*+O(d),\qquad
 (\Delta Z)'=\theta_*(a_\phi+Z_2')+O(d).                 \label{relativeaverage}
\end{equation}
The world-2 terms equal $Z_2'$ by its own exact equation; the unit part of $K_2$ supplies $a_\phi$. Since $|Z_2|\le\varepsilon_0/A_{\min}=:\epsilon$ where $A_{\min}>0$, choose $\epsilon\le1/4$. Let $Y=\Delta Z/D_*$. By quotient differentiation, replacing $\theta_*$ by $Y+O(d)$ in the second equation (not differentiating the remainder in the first),
\[
 Y'=\frac{a_\phi}{D_*}Y+O(d).
\]
Here $Z_2'$ is bounded by the fixed cap and geometry. Thus for any fixed transverse endpoints
\begin{equation}
 \theta_*(\xi_1)=
 \exp\left(\int_{\xi_0}^{\xi_1}\frac{a_\phi}{1+Z_2}\dd\xi\right)
 \theta_*(\xi_0)+O(d).\label{reltransport}
\end{equation}

The nonvanishing analytic curvature of the fixed connection shown in Section 3 guarantees an interior flow box with $\partial_R c_*$ one strict sign and $|\partial_R c_*|\ge a_0>0$. Indeed $\alpha=c_*\dd\xi$ in these coordinates. Pick fixed separated normalized compact smooth weights $\phi_L,\phi_R$ whose longitudinal supports are separated by $h_0>0$. Swap their labels if necessary so $a_R-a_L\ge g_0=a_0 h_0>0$ across the transverse interval. If $C_0=\max(1,\sup|c_*|)$, then
\[
 \frac{a_R}{1+Z_{2,R}}-\frac{a_L}{1+Z_{2,L}}
 \ge g_0-\frac{2C_0\epsilon}{1-\epsilon}\ge g_0/2
\]
by imposing $\epsilon\le\min(1/4,g_0/(8C_0))$. This is precisely the extra small action-amplitude gate on world 2; if it is GR, $Z_2=0$ and no smallness of world 1 is needed. With fixed $\xi_0<\xi_1$ the two strictly positive transport multipliers in \eqref{reltransport} are separated by a fixed positive constant, uniformly in world 2. Subtraction pins $\theta_*(\xi_0)=O(d)$, and gives $O(d)$ throughout the special box. On any other box a single weight provides bounded transport amplification and $O(d)$ error. Connectedness of the open preimage of $\operatorname{int}\J_m$, local overlap reachability, and a finite subcover of any compact target $\J'$ slightly larger than $\J$ yield $\|\theta\|_{\J'}\le Cd$; each chain of fixed closed boxes is inside the start chamber and independent of the unknowns. This includes points with zero curl. Since $K_2$ bounded, $\|u\|_{\J'}\le Cd$.

A related consequence of the same averaging will be needed with finite time data. For one world and $\epsilon_g=\|g\|_{J_m}$, the identity $VU=g$ implies longitudinal $U(R,\xi)-U(R_*,\xi)=O(\epsilon_g)$. In \eqref{averaged}, one longitudinal integration by parts directly on $Vg=v\partial_Rg$ with compact $\phi$ yields $\int\phi\beta Q,\int\phi\beta N=O(\epsilon_g)$, for each of the smooth coefficients in that equation. Hence $Z_1=U(R_*,\xi)+O(\epsilon_g)$ and $Z_1'=a_\phi Z_1+O(\epsilon_g)$. The same two-weight argument (with denominator one) and compact propagation gives
\begin{equation}
 \|U\|_{\J}\le C\|g\|_{\J_m}.\label{glock}
\end{equation}
No small action cap or derivative bound on $Vg$ is needed for this kinetic estimate. Together with \eqref{bg}, it also proves the previous two-defect upper $\|U\|_\J+\|F\|_\J\le C(\|g\|_{\J_m}+\|Vg\|_{\J_m})$.

\section{Hidden longitudinal regularity and minimax upper}
The on-shell identity \eqref{bg} contains more time regularity than the generic definition of $U$ alone:
\[
 V^2 U=(AU-F)/2-2H VU.
\]
The known physical flow has bounded smooth coefficients, $F$ has uniform $C^r$ time norm on every fixed compact segment, and the prior bounds $U,VU$ initially. Ordinary ODE differentiation through order $r$ gives a uniform $C^{r+2}$ time bound for $U$ on these segments. This step proves the longitudinal gain; Section \ref{sec:large} treats transverse regularity. For the previous pair, $u=U_1-U_2$ obeys the same bound and is already $O(d)$ on $\J'$. For starts in $\J$ choose a fixed short forward interval staying inside $\J'$ and use Taylor interpolation at $j\eta$ for $j=0,\ldots,r+1$: fixed Vandermonde weights solve
$\sum_j\lambda_{mj} j^l=l!\mathbf 1_{l=m}$ for $l=0,\ldots,r+1$ ($m=1,2$).
This is interpolation of a mathematically bounded state function, not extra observed $U$ tags. Taylor gives
\[
 \|V^m u\|_\J\le C(d\eta^{-m}+\eta^{r+2-m}).
\]
With $\eta=c_0 d^{1/(r+2)}$, $m=1$ yields $\|g_1-g_2\|_\J\le C d^{(r+1)/(r+2)}$ and $m=2$, along with \eqref{bg}, yields the action exponent $r/(r+2)$. Exact $d=0$ follows by limit. Thus the upper in Theorem \ref{thm:cont} is proved. For a noisy full record, select any admissible law consistent to within $\delta$ (such a law exists for an actual record); any two consistent laws differ in raw data by at most $2\delta$. The pairwise bound proves estimator existence for the stated small-amplitude class, without specifying an efficient algorithm. For larger error the fixed prior supplies a trivial bound.

\section{A sharp same-background physical family}
We give a fixed-domain genuine high-frequency construction, which also shows why the action and kinetic coefficient have distinct rates. All symbols here refer to the physical mixed chamber. Choose one fixed small closed flow box $[l,h]\times[-b,b]$ with coordinates $(R,\xi)$ and fixed center $(R_*,0)$, strictly within the positive image (work first on a slightly larger box). Choose fixed nested invariant rectangles $\J,\J_m,\J_+$ centered there strictly inside the box. A uniform positive forward time interval from $\J_m$ stays in $\J_+$. The calibrated exact backgrounds and positive prior slack are as above. Write $Y=(U,g)^T$. The two homogeneous equations are equivalent to the first-order system
\begin{align}
 U_R&=g/v,&
 g_R&=(AU-F)/(2v)-2Hg/v,\\
 F_\xi&=\frac{WZ}{w_*p^2}\big[(R-2S)U/2-F/2-3Hg\big].
 \label{goursat}
\end{align}
To verify the nontrivial converse, for smooth solutions of \eqref{goursat}, the first equations give $g=VU$, $Vg=(AU-F)/2-2Hg$. Because $WF=F_ZWZ$ and $WZ\ne0$, the last gives the actual $p^2F_Z=(R-2S)U/2-F/2-3Hg$, equivalently both identities \eqref{bg}. It remains to verify the auxiliary $U$ equals $U_{\rm def}=F_R-2\operatorname{div}(F_Z\nabla R)$. By homogeneity and $p^2=(VR)^2=-Z$,
\[
 (VR)U_{\rm def}=VF+2V(p^2F_Z)+6Hp^2F_Z.
\]
This follows by product differentiation using $VZ=-2(VR)V^2R$. Now $F+2p^2F_Z=(R-2S)U-6Hg$, so subtraction of $(VR)U$ gives
\[
 (VR)(U_{\rm def}-U)=[-2VS+6HB]U+
 [(R-2S)-6VH-6H^2]g=0,
\]
using the true $VS=H(R-4S)$, $VH=R/6-2S/3$ and $H^2=S/3$. Since $VR\ne0$ this is the genuine action derivative; \eqref{bg} is exactly $e=P_e=0$. Thus no artificial free curvature coefficient or approximate background constraint has been introduced.

Write \eqref{goursat} as $Y_R=M Y+d_0F$, $F_\xi=c_F F+\beta Y$, with
$M=\left(\begin{smallmatrix}0&1/v\\ A/(2v)&-2H/v\end{smallmatrix}\right)$ and
$d_0=(0,-1/(2v))^T$, and the last coefficients as displayed in \eqref{goursat}.
Set $Y(l,\xi)=0$ and $F(R,0)=e^{iN(R-R_*)}\chi(R)$, with fixed smooth real $\chi$ supported strictly inside $(l,h)$, $\chi(R_*)=1$, zero on a fixed left interval $[l,l+\eta_0]$. Use complex solutions then take real part. Let $P(R,s;\xi)$ be the fundamental matrix of $Y_R=MY$, and $K(R,s;\xi)=P(R,s;\xi)d_0(s,\xi)$. It is smooth on the compact triangular domain and $K_1(R,R;\xi)=0$. Exact modulation $F=e^{iN(R-R_*)}f$ solves
\begin{align*}
 Y&=e^{iN(R-R_*)}T_N f,&
 T_N f(R)&=\int_l^R e^{-iN(R-s)}K(R,s;\xi) f(s)\dd s,\\
 f_\xi&=c_F f+\beta T_N f,& f(R,0)&=\chi(R).
\end{align*}
For every integer $m\ge0$, let $E_m$ be the complex $C^m$ functions of $R$ vanishing on $[l,l+\eta_0]$. Changing variables $u=R-s$ in the integral gives
$\int_0^{R-l}e^{-iNu}K(R,R-u;\xi)f(R-u)\dd u$.
Differentiating $R$ at fixed $u$ produces no $N$ factor: moving upper-endpoint terms are zero by the left zero margin and all derivatives through order $m$ vanish there. Thus $T_N:E_m\to E_m^2$ and each fixed $\xi$ derivative of this operator have uniform norms independent of $N$. They preserve the zero margin. The transverse linear Banach-space ODE for $f$ therefore has a unique solution on the same fixed $[-b,b]$ with uniform $C^m_R$ norm by its successive-integral series and Gronwall, for positive and negative $\xi$. Compatibility by uniqueness in $E_0$ gives smoothness; differentiating the operator equation in $\xi$ inductively bounds every fixed mixed derivative of the envelope independently of $N$. No shrinking analytic existence radius is invoked.

One integration by parts in the lag $u$ bounds $T_Nf$ by $C/N$, because kernels and envelope derivatives are uniformly bounded and the upper endpoint is zero. The first component has zero lower-endpoint kernel $K_1(R,R)=0$, so a second integration by parts gives $|(T_N f)_1|\le C/N^2$; the upper endpoint derivatives again vanish, remaining lower-endpoint derivative uniformly bounded. Consequently the real scaled family
\[
 F_N=\lambda N^{-r}\operatorname{Re}[e^{iN(R-R_*)} f(R,\xi)]
\]
with analogous scaling of $Y$ has uniformly bounded $C^r$ action, $\|U_N\|\le C N^{-(r+2)}$, $\|g_N\|\le C N^{-(r+1)}$. Fixed small $\lambda>0$ meets prior slack, and for large $N$ the small amplitude cap and $1+U_N\ge\mu$ hold. A smooth cutoff equal one on a neighborhood of $\J_+$ and supported inside the strictly mixed attained image extends $F_N$ without changing any derivatives on the observed chamber. Actual $F_N$ at the fixed center is $\lambda N^{-r}$; the full homogeneous correction tensor is exactly zero there and on all of $\J_+$ by the converse.

For the true tensor equation put $p_N^{\rm can}=(1+U_N)h_N'$, giving the exact first-order system
\[
 h_N'=p_N^{\rm can}/(1+U_N),\qquad
 (p_N^{\rm can})'=-3H p_N^{\rm can}-(1+U_N)k^2a^{-2}h_N.
\]
The derivative $VU_N$ cancels exactly. The coefficient matrix and initial momentum $1+U_N(z)$ differ from the GR quantities by $O(\|U_N\|)$; calibrated $h'(0)$ is identical. Uniform bounded coefficients and Duhamel over the fixed common horizon give full all-start raw-wave error $O(N^{-(r+2)})$.

To obtain lower sizes for all three targets, on $\xi=0$ take fixed $0<a_*<\pi/3$ and the interval $[R_*,R_*+a_*/N]$ inside $\J$. Here $f(R,0)=\chi(R)$ and $\chi\ge1/2$ for large $N$, so true real $F_N\ge\lambda N^{-r}/4$. With $v<0$ fixed and bounded away from zero, \eqref{goursat} and the prior small $U_N,g_N$ bounds give $(g_N)_R\ge cN^{-r}$ there. Integrating over length $a_*/N$ forces $\|g_N\|_\J\ge c'N^{-(r+1)}$. Also $(U_N)_{RR}=(g_N)_R/v-g_Nv_R/v^2\le-c''N^{-r}$. The midpoint second difference has magnitude at least $c''N^{-r}(a_*/N)^2/4$ by the triangular integral weight, hence $\|U_N\|_\J\ge c'''N^{-(r+2)}$. Thus all three target lower sizes hold simultaneously on the same true worlds.

For small $\delta$ choose $N=\lceil (C/\delta)^{1/(r+2)}\rceil$, with $C$ the uniform raw difference constant. The full reports can both equal GR exactly under allowed deterministic noise; any estimator incurs at least half each corresponding separation by triangle inequality. This gives lower orders $\delta$, $\delta^{(r+1)/(r+2)}$, $\delta^{r/(r+2)}$ even with the entire continuum of start/time data, proving Theorem \ref{thm:cont} on the fixed class. In particular complete raw waves cannot yield a Lipschitz action inverse, despite an exactly unique and Lipschitz kinetic component.

\section{The unrestricted-amplitude continuum phase}\label{sec:large}
The previous small-amplitude argument uses positive denominators in
\eqref{reltransport}; these may vanish when $F_2$ is not small.
We now prove uniform sharp rates on a sufficiently large prior by retaining
the exact undivided equations \eqref{relativeaverage}. The proof also gives
exact two-law rigidity for every finite cap.

\subsection{Hidden transverse regularity}
Use the specific flow invariant $\xi=\log y-(20/21)\log x$, so $V\xi=0$.
The notation $M,d_0,Y$ is as in \eqref{goursat}. For
$\ell=((R-2S)/2,-3H)$, that equation gives
$\ell Y=p^2F_Z+F/2$. The right side has uniformly bounded pure $\xi$
derivatives through $r-1$ on each fixed compact interior box.
Variation of constants from a fixed $R_0$ in the box reads
\[
 Y(R,\xi)=P(R,R_0;\xi)Y(R_0,\xi)+
 \int_{R_0}^R P(R,s;\xi)d_0(s,\xi)F(s,\xi)\dd s,
\]
where the fundamental matrix $P$ is smooth and known. The row
$\ell(R,\xi)P(R,R_0;\xi)$ for the anchor vector has derivative at
$R_0$ determined by
\[
 V\ell+\ell(vM)=((VR-3HR+6HS)/2,3S),\qquad
 \det\begin{pmatrix}\ell\\ V\ell+\ell(vM)\end{pmatrix}
   =\tfrac32 H VR\ne0 .
\]
Both follow directly from $VS=H(R-4S)$, $VH=R/6-2S/3$, $H^2=S/3$.
Choose two distinct fixed sufficiently close longitudinal points
$R_0,R_1$ whose rows are independent at the central $\xi$; the nonzero
derivative determinant divided by $v$ ensures this. In a fixed
transverse neighborhood the row inverse and its derivatives are bounded.
Subtracting the known-coefficient forcing integrals from the values of
$\ell Y$ at the two points and inverting the rows proves that
$Y(R_0,\xi)$ has uniformly bounded $\xi$ derivatives through $r-1$.
Propagation by the same integral and a finite compact cover give that bound
throughout the target interior. This is a prior compatibility estimate,
not additional observed values of $F_Z$ or derivatives of data.
In particular every anchor $\theta_*(\xi)$ of Section 4 has a uniform
$C^{m}$ bound with $m=r-1$.

\subsection{Two exact profile obstructions}
Set $B_2(R,\xi)=1+F_2/A$, and let
$D_\phi=\int\phi B_2$, $a_\phi=\int\phi c_*$,
$Z_\phi=\int\phi(F_1-F_2)/A$, all longitudinal integrals.
The argument of \eqref{relativeaverage} applies to arbitrary smooth fixed
compactly supported real weights (by linearity and the same transfers).
In each fixed box, with $T=\theta_*$,
\begin{equation}
 Z_\phi=D_\phi T+O(d),\qquad
 Z_\phi'=(a_\phi+D_\phi')T+O(d),\qquad
 u=TK_2+E,\quad \|E\|_\infty\le Cd.\label{undivided}
\end{equation}
No small-amplitude requirement or differentiation of the two errors is used.

Here are the algebraic profile facts required to treat a vanishing $D_\phi$.
Write $t=x/y>0$ (not time); for homogeneous functions $y^j f(t)$,
\[
 D_j f=(a_0-b_0)t f'+b_0 j f,\qquad
 W_j f=(s_0+r_0t)f'-r_0 j f .
\]
Thus $D(y^j f)=y^jD_j f$, $W(y^j f)=y^{j-1}W_j f$.
Put $\bar R=r_0t+s_0$, $\bar S=t+1$,
$\bar A=(\bar R+2\bar S)/3$,
$\bar Z=-3\bar S[(12/25)t+32/49]^2$,
$\bar p^2=-\bar Z$, $\bar w=-r_0-s_0(20/21)/t$.
Direct substitution into \eqref{W} gives
\[
 c_*(t)=-\frac{148176t^3+315315t^2+163800t}
 {302526t^4+1449861t^3+2589335t^2+2042000t+600000}<0 .
\]
The true longitudinal field visits an open interval of $t$ on every open
longitudinal segment since $Dt=(6/35)t$.

The physical scalar residual
$\mathcal H[F]=F-AU_{\rm def}+2V^2U_{\rm def}+4HVU_{\rm def}$
vanishes for each legal law. It involves at most one $\xi$ derivative, by
the identity for $U_{\rm def}$ following \eqref{goursat} and
$F_Z=WF/WZ$. Consider the putative profile
$F=-A+A c_* L(\xi)$. For an explicit rational computation,
define $f_0=-\bar A$, $f_1=\bar A c_*$, $f_2=0$ and
\[
 l_i=\bar p^2 W_1 f_i/(W_3\bar Z)\ (i=0,1),\qquad
 l_2=\bar p^2 f_1\bar w/(W_3\bar Z).
\]
These are the coefficients of $1,L,L'$ in $p^2F_Z/y$.
The corresponding coefficients in $U_{\rm def}$ and
$\mathcal H[F]/y$ are
\begin{align*}
 u_i&=\frac{D_1(f_i+2l_i)-6l_i}{D_1\bar R},\
 E_i&=f_i-\bar A u_i+\frac{2\bar S}{3}D_0^2u_i
             +\frac{D_1\bar S-4\bar S}{3}D_0u_i .
\end{align*}
These follow from $V=-HD$ and the exact $U_{\rm def}$ identity.
All quantities are rational on $t>0$ without poles there (the physical
denominators $VR,WZ$ are nonzero). Direct rational reduction gives
$u_0-u_2=-1$, $E_2=E_0$. For a short exact independence certificate,
the rows $(E_0(t),E_1(t))$ at $t=1,2$ are
\[
 \begin{aligned}
 E_0(1)&=\tfrac{70271631193038}{106580883208835},&
 E_0(2)&=\tfrac{392919271901}{353431369235},\\
 E_1(1)&=\tfrac{153088488936586346023272275253}{1860613482105711045533138027150},\\
 E_1(2)&=\tfrac{205526139795713459131396713}{401288595244366526917886575}.
 \end{aligned}
\]
The two-row determinant is positive by rational cross multiplication;
the stated formulas and the accompanying exact symbolic check verify
all three identities. Rational analyticity makes $E_0,E_1$ independent
on every open positive $t$ interval, not just one containing those sample
points. In particular the residual identity is
\[
 \mathcal H[-A+A c_* L]/y=E_0(t)(1+L')+E_1(t)L .
\]
It gives two consequences.

First, a legal $1+F/A=c_* L(\xi)$ with $L\ne0$ on an open
longitudinal-transverse box is impossible: independence forces $L=0$.
Second, on any entire open longitudinal slice where $1+F/A=0$,
the two functions $c_*$ and $\partial_\xi(1+F/A)$ are independent.
Otherwise $\partial_\xi(1+F/A)=q c_*$ there for a constant $q$.
The profile and its first transverse derivative equal those of the
above ansatz with $L=0,L'=q$ on the slice. All needed longitudinal
derivatives coincide; the residual forces $q=-1$. Then
$U_{\rm def}=u_0-u_2=-1$, impossible since $K\ge\mu>0$.
Both facts hold for $C^4$ limits of legal laws, since the residual
uses derivatives of $F$ of order at most four.

\subsection{Sharp blow-up bound}
We prove $\|\theta\|\le C d^{m/(m+1)}$ on any compact interior target.
First note exact two-law uniqueness in the same prior, even for $C^4$
limits of its laws: when $d=0$, \eqref{undivided} gives
$D_\phi T'=a_\phi T$ for all weights. If $T\ne0$ somewhere,
a nonnegative weight has $a_\phi\ne0$, so $T'\ne0$ locally and
$B_2=c_*T/T'$ pointwise, contradicting the first profile fact.
Thus $u=0$, and \eqref{bg} gives $F_1=F_2$.
Compactness of the fixed $C^r$ prior in $C^{r-1}$ on smaller boxes
and continuity of the true TT system (its coefficients involve at most
third derivatives of $F$) imply that $d_n\to0$ forces
$\sup|\theta_n|\to0$ on any slightly enlarged compact target.
Indeed every subsequence admits convergent world pairs, whose exact
coincident raw histories force equality locally, and positivity and
homogeneous matching pass to the $C^4$ limit.

Suppose the claimed modulus fails. On a fixed local box around a limit
target point, by the common-future estimate choose violating anchor
values $|T_n|/d_n^{m/(m+1)}\to\infty$ with $d_n>0$ and $d_n\to0$.
By compactness pass to $F_{2,n}\to F_*$ in $C^{r-1}$ on smaller boxes,
and denote $B_*=1+F_*/A$. Choose local doubling peaks: starting from
a violating point, when $|T_n|$ exceeds twice the current amplitude
within distance current amplitude$^{1/m}$, move there. The process stops
because amplitudes double and are bounded; total displacement is bounded by
a geometric sum $C\sup|T_n|^{1/m}\to0$ on the enlarged interval. Thus all
steps lie inside the fixed margins. At the endpoint $\xi_n\to\xi_0$, put
$\lambda_n=|T_n(\xi_n)|$, $h_n=\lambda_n^{1/m}$. We have
\[
 |T_n|\le2\lambda_n \quad (|\xi-\xi_n|\le h_n),\qquad
 d_n/(\lambda_n h_n)\to0.
\]
After selecting a sign subsequence, $T_n(\xi_n)/\lambda_n=\pm1$.
At scale $h_n$, $\tau_n(s)=T_n(\xi_n+h_ns)/\lambda_n$ has bounded
sup norm and bounded $m$th derivative; fixed Taylor stencils give bounded
intermediate derivatives on $[-1/2,1/2]$. Hence a subsequence converges in
$C^1$ there to $\tau$ with $|\tau(0)|=1$.

If $B_*(\cdot,\xi_0)$ is not identically zero, choose a fixed compact
weight with $D_{\phi,*}(\xi_0)\ne0$. On a fixed transverse neighborhood
this row remains bounded away from zero. Equations \eqref{undivided}
give, for $Z_{\phi,n}/\lambda_n$, a scalar linear ODE with coefficient
$(a_\phi+D_{\phi,n}')/D_{\phi,n}$ and an $O(d_n/\lambda_n)$ forcing.
Its initial value at $\xi_n$ converges to $\pm D_{\phi,*}(\xi_0)$.
Uniform convergence of coefficients and Gronwall forward and backward
give a nonzero normalized limit $T_n/\lambda_n\to\tau$ on a smaller
fixed interval. For every other fixed compact weight, passing in
integrated form to \eqref{undivided} yields $D_{\phi,*}\tau'=a_\phi\tau$.
Thus $B_*=c_*\tau/\tau'$ on an open interval where $\tau\ne0$;
the first profile obstruction applies. This argument did not assume an
a priori normalized bound away from the doubling scale.

If instead $B_*(\cdot,\xi_0)=0$, the second profile fact provides two
fixed compact weights such that the vectors $a=(a_{\phi_1},a_{\phi_2})$
and $b=(D_{\phi_1,*}',D_{\phi_2,*}')$ at $\xi_0$ are independent:
choose two nonproportional point evaluations, then sufficiently small
smooth compact bumps. Write $D_n$ and $Z_n$ for the two-row vectors.
They satisfy $D_n(\xi_n)\to0$, $D_n'(\xi_n)\to b$. If
$\|D_n(\xi_n)\|/h_n$ is bounded, pass to a subsequence and scale by $h_n$.
Taylor gives $D_n(\xi_n+h_ns)/h_n\to D_0+s b$ in $C^1$.
Equation \eqref{undivided} gives
$Z_n(\xi_n+h_ns)/(\lambda_n h_n)\to (D_0+s b)\tau$ and its scaled
derivative tends to $(a+b)\tau$, because $d_n/(\lambda_n h_n)\to0$.
Consequently
\begin{equation}
 (D_0+s b)\tau'(s)=a\tau(s).\label{blowup}
\end{equation}
Since $\tau$ is nonzero near zero, $a\ne0$ forces $\tau'\ne0$ there,
so $D_0+s b$ is collinear with $a$ on an open interval, impossible.

The remaining case is $\sigma_n=\|D_n(\xi_n)\|\gg h_n$ with
$\sigma_n\to0$. Use scale $\sigma_n$ instead; again
$D_n(\xi_n+\sigma_ns)/\sigma_n\to D_0+s b$, now $\|D_0\|=1$.
Pick a row with nonzero component of $D_0$; its scaled coefficient
stays bounded away from zero on a fixed small $s$ interval.
For this row define $W_n=Z_{j,n}(\xi_n+\sigma_ns)/(\lambda_n\sigma_n)$.
Then \eqref{undivided} implies
\[
 T_n/\lambda_n=W_n/(D_{j,n}/\sigma_n)+O(d_n/(\lambda_n\sigma_n)),
 \qquad W_n'=(a_{j,n}+D_{j,n}')T_n/\lambda_n+O(d_n/\lambda_n).
\]
Unscaled quantities on the right are evaluated at the scaled point.
Both errors tend to zero. A scalar linear ODE as before with nonzero
initial limit $\pm D_{0,j}$ gives uniform convergence to a nonzero limit
and hence bounded convergent normalized $T_n/\lambda_n$ on this interval.
Passing both rows to the limit gives \eqref{blowup} again.
This contradiction in all cases proves the claimed modulus; no rate
of convergence of the compactness subsequence or numerical constant is
assumed. In particular, $\kappa_*:=m/(m+1)=(r-1)/r$.

To recover all targets, on each fixed local box $u=TK_2+E$ with
$T=O(d^{\kappa_*})$, $E=O(d)$. Since $VT=0$, the uniform longitudinal
$C^{r+2}$ bound from Section 5 applies to $E$ as well. Its interpolation
therefore gives $VE=O(d^{(r+1)/(r+2)})$ and $V^2E=O(d^{r/(r+2)})$.
By \eqref{bg},
\[
 \Delta g=Tg_2+VE,\qquad
 \Delta F=T(F_2+A)+AE-2V^2E-4HVE.
\]
As $(r+1)/(r+2)>\kappa_*>r/(r+2)$ for $r\ge5$, this proves all
unrestricted-amplitude upper bounds. Use the same deterministic
consistent-set selection as in Section 5; the upper is uniform over
each fixed legal cap.

\subsection{Matching unrestricted-amplitude lower}
Use the same fixed small positive flowbox and nested rectangles as in
Section 6. To construct a non-null legal comparison law set
$F_2(R,0)=-A(R,0)$, $Y_2(l,\xi)=0$. Solving \eqref{goursat}
by the ordinary longitudinal Volterra operator $\mathcal T_\xi$ gives
$Y_2=\mathcal T_\xi F_2$, $\partial_\xi F_2=(c_F+\beta\mathcal T_\xi)F_2$.
Exactly as in Section 6, the linear Banach ODE on each fixed
$C_R^j$ space gives a smooth solution on the fixed box, in both directions
from $\xi=0$. Its sup bound is uniform as the longitudinal width is
made small, since $\|\mathcal T_\xi\|_{C^0\to C^0}$ is bounded by a
constant times that width. Fix the width sufficiently small that
$K_2\ge3/4$. On $\xi=0$ the true $g_{2,R}=(AU_2+A)/(2v)-2Hg_2/v$
is strictly negative bounded away from zero (because $v<0$ and $Y_2$
is small on this short fixed interval). Thus $g_2$ is nonzero at the
fixed center $R_*$. Also $F_2+A=O(|\xi|)$ on the box.

For fixed small $\lambda>0$, take a smooth real bump $\chi$ of
support $(-1,1)$ with $\chi(0)=1$, and
$\vartheta_h(\xi)=\lambda h^{r-1}\chi(\xi/h)$.
For the difference law impose $\Delta Y(l,\xi)=\vartheta_he_1$,
$\Delta F(R,-b)=0$. With $P$ the true fundamental matrix,
\[
 \Delta Y=\vartheta_h P(R,l;\xi)e_1+\mathcal T_\xi\Delta F,\quad
 \partial_\xi\Delta F=(c_F+\beta\mathcal T_\xi)\Delta F+
                         \vartheta_h\beta P(R,l;\xi)e_1 .
\]
The source has support of length $2h$. Gronwall in each fixed
$C^j_R$ space gives $\|\Delta F\|_{C^j_R}\le C_j\lambda h^r$,
including the tail after the support. Differentiating the equation
$k-1$ times gives $\|\partial_\xi^k\Delta F\|_{C^j_R}
\le C_{jk}\lambda h^{r-k}$ for $1\le k\le r,\ j+k\le r$,
by induction and the smooth known operators.
Thus $F_1=F_2+\Delta F$ belongs to one fixed finite $C^r$ prior,
has positive kinetic factor for small $h$, and is a genuine legal
same-background law by the converse of \eqref{goursat}.

The vector $(K_2,g_2)^T$ obeys the longitudinal $Y$ system with
forcing $F_2+A$ and anchor $e_1$. Therefore, exactly,
\[
 \Delta Y-\vartheta_h(K_2,g_2)^T
      =\mathcal T_\xi[\Delta F-\vartheta_h(F_2+A)]=O(h^r).
\]
At $(R_*,0)$ the two target separations are bounded below by
constants times $h^{r-1}$ since $K_2$ and $|g_2|$ are bounded below.
But $g_1/K_1-g_2/K_2=O(h^r)$ on the whole box: cancellation follows
from the last identity and positive $K_i$. The true TT equations, with
the same backgrounds, common calibration and fixed horizon, then give
raw-wave difference $O(h^r)$ by Duhamel. Choose $h$ of order
$\delta^{1/r}$ for indistinguishable reports; the usual two-point
triangle argument gives the matching $U$ and $g$ lower.
The high-frequency exact family of Section 6 on the same geometry,
center and horizon supplies the $F$ lower on that very prior
(take a finite cap large enough for both fixed constructions and GR,
with positive slack). The lower does not apply to every prescribed
finite cap, and does not classify intermediate amplitude thresholds.

\section{One positive time per available start}
We now prove Theorem \ref{thm:finite} relative to GR. The calibrated actual/reference pair satisfies exactly
\[
 w_z''+3H_z w_z'+\omega_z^2 w_z=-f(\Phi_t z) h_z',\quad
 f=VU/(1+U),\quad w_z(0)=w_z'(0)=0 .
\]
The exact on-shell longitudinal regularity above gives a uniform $C^{r+1}$ bound on $f$ along trajectories. The real reference Green function $G_z(t,s)$ for this scalar inhomogeneous equation, $G_z(s,s)=0$, $\partial_tG_z(s,s)=1$, has $G_z(t,s)=(t-s)+O((t-s)^2)$ by uniform $t$ derivative bounds, while $h_z'(s)=1+O(s)$ by uniform actual ODE control. These are proof estimates, not access to $h'$.

Choose a compact intermediate $\J'$ strictly between $\J$ and $\J_m$. For $z\in\J'$, $j=0,\ldots,r$, the shifted starts $z_j=\Phi_{j\eta} z$ lie in $\J_m$ for uniformly small $\eta$, with subsequent $\eta$-histories inside $\J_+$. Duhamel gives their one-time observations
\[
 -w_{z_j}(\eta)/\eta^2=\int_0^1 K_j(u) f(\Phi_{\eta(j+u)}z)\dd u,
 \quad K_j(u)=G_{z_j}(\eta,\eta u)h_{z_j}'(\eta u)/\eta .
\]
Uniformly across starts and worlds,
$K_j(u)=1-u+O(\eta(1-u))$.
Each reset $a(0)=1$ is handled by its own reference kernel; only the state function $f$ is shared along the shifted orbit. Taylor to degree $r$ at $z$:
\[
 f(\Phi_{\eta(j+u)}z)=
 \sum_{l=0}^r\frac{\eta^l}{l!}(V^lf)(z)(j+u)^l+O(\eta^{r+1}).
\]
The moment matrix $M_{jl}=\int_0^1K_j(u)(j+u)^l\dd u$ approaches $M^0_{jl}=\int_0^1(1-u)(j+u)^l\dd u$ uniformly with $O(\eta)$ error. Its limiting column is a degree-$l$ polynomial in $j$ with leading coefficient $1/2$, so
$\det M^0=2^{-(r+1)}\prod_{0\le i<j\le r}(j-i)\ne0$.
Thus a fixed sufficiently small $\eta$ ensures uniformly bounded actual inverse by the Neumann series. This is a modulus proof involving the unknown actual $K_j$, not an estimator requiring its observed values. Applying it to the Taylor system with raw data of size $\delta$ gives
\[
 \|f\|_{\J'}\le C(\delta\eta^{-2}+\eta^{r+1}),\quad
 \|Vf\|_{\J'}\le C(\delta\eta^{-3}+\eta^{r}).
\]
Since $g=Kf,\ Vg=K Vf+gf$ and the priors bound $K,g,f$, these are the analogous bounds on $g,Vg$. Equation \eqref{glock} on the nested intermediate rectangle and \eqref{bg} prove Theorem \ref{thm:finite}. All observations used are the same time $\eta$ at each available start; shifted start states are part of the assumed continuum and do not constitute derivative data.

The earlier $r-3$ positive tags $j\eta$ ($j=1,\ldots,r-3$) also give stencils for $w''(0),w'''(0)$ with error $C(\delta\eta^{-m}+\eta^{r-1-m})$ ($m=2,3$), via Taylor through degree $r-2$, known initial zeros and the Vandermonde after factoring $j^2$. Since $w''=-f$, $w'''=-Vf+6Hf+f^2$ initially, \eqref{glock} and \eqref{bg} yield kinetic/action rates $\delta^{(r-3)/(r-1)}$, $\delta^{(r-4)/(r-1)}$. The shifted-start result improves these sufficient bounds. Finally $f$ uniformly $C^{r+1}$ in time and the TT ODE give waves uniformly $C^{r+3}$; local Lagrange interpolation on a time mesh $O(\delta^{1/(r+3)})$ gives continuum pair discrepancy $O(\delta)$. This proves the dense-grid corollary in both amplitude regimes, not an optimal finite menu theorem.

\section{Scope and reproducibility}
\enlargethispage{\baselineskip}
\begin{center}
\begin{tabular}{lll}
\toprule
Raw observation & Kinetic target $U$ & Action target $F$\\
\midrule
Continuous, small amplitude class & $\Theta(\delta)$ & $\Theta(\delta^{r/(r+2)})$\\
Continuous, sufficiently large fixed cap & $\Theta(\delta^{(r-1)/r})$ & $\Theta(\delta^{r/(r+2)})$\\
One common time per all starts (GR-null) & $O(\delta^{(r+1)/(r+3)})$ & $O(\delta^{r/(r+3)})$\\
\bottomrule
\end{tabular}
\end{center}
Exact recovery holds for arbitrary admissible pairs; the upper rates hold on every fixed legal cap, while the two matching lower regimes concern fixed small attained chambers. Intermediate thresholds remain open. No claims concern arbitrary actions, noisy homogeneous backgrounds, unobserved invariants, nonlinear waves or laboratory resources. The kinetic factor is derived here, rather than assumed from scalar-tensor propagation \cite{BS}. Reproducible exact checks supplement the self-contained proofs. ChatGPT extensively assisted mathematical research, analysis, checking and drafting under the author's direction; the author is responsible for the results. No external peer review or experiment is claimed.

\end{document}